\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,mathtools,microtype,xcolor,fancyhdr}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\definecolor{navy}{HTML}{143452}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\shorttitle}{Integers from pairs of iteration structures}
\author{Etsuo Kato\\[-1pt]\small\href{mailto:etsuokato.r@gmail.com}{\texttt{etsuokato.r@gmail.com}}}
\date{31 December 2026}

\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\RF}{\mathcal R}
\newcommand{\Per}{\operatorname{Per}}
\newcommand{\e}{\mathrm e}

\newcommand{\id}{\mathrm{id}}
\newcommand{\Del}{\Delta}
\title{\color{navy}Defining the Integers from Pairs of\\ Individually O-Minimal Iteration Structures}
\hypersetup{pdftitle={Defining the Integers from Pairs of Individually O-Minimal Iteration Structures},pdfauthor={Etsuo Kato}}
\begin{document}
\maketitle
\begin{abstract}
We construct a continuum of real analytic time-one maps with pairwise disjoint graphs and exponentially small differences. Each map separately generates an o-minimal expansion of the real field and recovers ordinary multiplication from addition. Any two distinct maps uniformly define the integers without parameters. With real parameters each pair of distinct maps defines exactly the projective sets. The transition $H$ between their trajectories also defines multiplication and the integers over the ordered additive group, although $H(t+s)-H(t)\to s$ for every fixed $s$.

We prove derivative bounds for asymptotically linear changes of time under a finite iterated exponential bound. A finite semialgebraic normalization also recovers the integers for constructed smooth pairs with difference $\exp(-t^\alpha)P(t)$ for every $\alpha>0$ and every nonconstant smooth periodic $P$, even when $P$ vanishes on intervals.
\end{abstract}

\section{Introduction}
A \emph{trajectory} is a continuous strictly increasing function on a right ray tending to infinity. Transporting translations along a trajectory $F$ gives a continuous iteration wherever the expressions are defined,
\[
 f^{[s]}(x)=F(F^{-1}(x)+s),\qquad f=f^{[1]}.
\]
The inverse clock $A=F^{-1}$ satisfies Abel's equation $A(f(x))=A(x)+1$. For a second trajectory $G$ there are three natural observations: the transition $F^{-1}\circ G$, the difference $F-G$, and the pair of time-one maps. The last observation forgets the choice of continuous interpolation. Can it still distinguish integer times?

Write $\RF=(\R;<,+,\cdot)$ and $\A=(\R;<,+)$. All functions on rays are named by their graphs. We call a function individually o-minimal if adjoining its graph to $\RF$ gives an o-minimal structure. Families below are indexed externally. We do not assume that the whole family is definable in a single o-minimal expansion. For the maps below, the field operations can already be recovered from a single graph and addition. The second graph supplies the integers. The transition by itself also recovers both multiplication and the integers over the ordered additive group.

\begin{theorem}\label{main}
There are a ray $J$ and real analytic increasing maps $f_c:J\to J$, $0\le c\le1$, with the following properties.
\begin{enumerate}
\item Each $f_c$ is the time-one map of an individually o-minimal real analytic trajectory $F_c(t)=t+O(t^{-1})$, with $F_c'(t)\to1$. Each $f_c$ is individually o-minimal and $f_c(x)=x+1+o(1)$.
\item If $c<d$, then $f_c(x)>f_d(x)$ on $J$, and $f_c(x)-f_d(x)=O(\e^{-\pi x})$.
\item One parameter-free formula in $(\R;+,f_c,f_d)$ defines $\Z$ for every $c\ne d$. Neither trajectory nor any fractional iterate is named.
\item One parameter-free formula in $(\R;+,f_c)$ defines ordinary real multiplication for every $c$. Thus for $c\ne d$ the two graphs and addition uniformly define $(\R;+,\cdot,\Z)$ without parameters. With real parameters, the sets definable in this two-graph structure in every finite dimension are exactly the projective sets.
\end{enumerate}
For $c<d$, the transition $H=F_c^{-1}\circ F_d$ has no fixed point on a tail and $H(t+s)-H(t)\to s$ for every fixed $s$. Nevertheless $(\A,H)$ defines both $\Z$ and ordinary real multiplication without parameters. With parameters its definable sets are exactly the projective sets.
\end{theorem}

The domain ray supplies order. Our formula for $\Z$ uses only comparisons of differences and local maxima, independently of the reconstruction of multiplication. Although a single graph recovers the field, individual o-minimality prevents it from defining $\Z$ even with parameters. Each pair has undecidable theory since it defines standard arithmetic. Parameters in the projective-set assertion are essential by countability of the language. The assertion for the transition uses just its graph over $\A$ and does not use either time-one map. The formulas in Proposition~\ref{increment} and Theorem~\ref{window} may depend on a subgroup index or sampling window.

\paragraph{Background and scope.}
Rolin, Speissegger and Wilkie \cite[Theorems 1 and 2(1), Corollary and the paragraph following it]{RSW} explicitly observe that two o-minimal expansions of the real field can jointly define $\Z$. Their decomposition writes any smooth function near $[-1,1]$, on that interval, as the sum of two individually o-minimal smooth functions. For example, take $\exp(-1/x^2)\sin(\pi/x)$ extended by zero at the origin and invert its nonzero zeros. Even two disjoint smooth time-one maps giving both the additive definition and the projective-set conclusion follow by combining that decomposition with our estimate in Section~\ref{smooth}.

Theorem~\ref{main} provides real analyticity and a continuum of maps for which every distinct pair works with the same formula. The explicit differential equation comes from Rolin, Sanz and Sch\"afke \cite[Corollary 2.10 and discussion of (2.5), preprint numbering]{RSS}. Their planar solutions are \emph{interlaced} in the following sense: the difference of two distinct solutions has a continuous argument tending to infinity in absolute value at the singular endpoint. Each solution is individually o-minimal, but no two belong to a common o-minimal expansion. Le Gal, Sanz and Speissegger \cite{LSS} give a dichotomy for planar linear systems. We use the oscillation after scalar projection and passage to time one. We include the elementary additive case of Miller's extraction method \cite{Miller} to track the parameters.

The periodic drift and period-group argument for exponential Abel coordinates come from \cite[Section~6]{Kato}. Corollary~\ref{abelpair} records their consequence for the ordered additive group with just the transition named. Chernikov, Kaplan and Padgett \cite{CKP} prove individual o-minimality for restrictions of analytic Abel coordinates for $x\mapsto\e^x-c$ with $c\le1$ under their positive derivative hypotheses. Their inverse coordinates have transexponential growth. Section~\ref{growth} explains a limitation of this mechanism at slower growth rates. In particular the examples in Theorem~\ref{main} require a different way of detecting the integers.

\paragraph{Contributions.}
The smooth two-map example combines the decomposition of \cite{RSW} with our estimates. For single maps, existence of multiplication follows from the criteria of \cite{Poston,MS}. Proposition~\ref{power} gives a uniform formula without assuming o-minimality. Theorem~\ref{main} combines the analytic family from \cite{RSS} with a separation argument and recovers the field even from the transition by measuring a halving time. Theorem~\ref{rigidity} bounds derivatives across separate structures. Theorem~\ref{window} removes amplitude trends from finite samples, and Theorem~\ref{allpowers} applies it even after cancellation. Corollary~\ref{abelpair} is an additive consequence of \cite[Theorem 6.6]{Kato}. For unequal parameters, Proposition~\ref{equiv} reduces the multiplication question to the existence of a definably ordered dense set of order type $\omega$.

\section{Time-one maps and their transition}\label{timeone}
We first record two elementary facts about observations on a ray. Changing a bounded initial segment has no effect on the asymptotic tests below. O-minimality is asserted for the stated restrictions only.

\begin{lemma}[Miller's extraction principle, special case]\label{extract}
Suppose a definable set $S$ agrees on some tail with a sequence
$x_n=an+b+o(1)$, $a>0$, indexed by all sufficiently large integers. Then
\[
 \mathcal D(S)=\{u:\ \forall\epsilon>0\ \forall T\ \exists x,y\in S\
 [x,y>T,\ |x-y-u|<\epsilon]\}=a\Z .
\]
Only order and addition are needed in addition to the definition of $S$.
\end{lemma}
\begin{proof}
For fixed $j\in\Z$, $x_{n+j}-x_n\to aj$. Conversely take pairs tending to infinity with differences tending to $u$. Subtracting the two error terms gives a sequence in the closed set $a\Z$ tending to $u$.
\end{proof}

If $J$ is a right ray with a finite left endpoint, $u\ge0$ is equivalent to $\forall x\in J,\ x+u\in J$. Thus a graph with domain $J$ supplies the order in the additive group. A local maximum of a difference is definable by comparing its values on some neighborhood, with no derivative symbol.

\paragraph{The uniform formula.}
Let $L_1,L_2$ be the two graph predicates. Use the following abbreviations, with $0$ and subtraction defined by addition. Write $u\le v$ for $\mathrm{Pos}(v-u)$ and $u<v$ for $u\le v\land u\ne v$, where
\[
 \mathrm{Dom}(x):=\exists y\,L_1(x,y),\qquad \mathrm{Pos}(w):=\forall x\,(\mathrm{Dom}(x)\Rightarrow \mathrm{Dom}(x+w)).
\]
Define
\begin{align*}
 \mathrm{Diff}(x,z)&:= \mathrm{Pos}(z)\land\exists a,b\,\big(L_1(x,a)\land L_2(x,b)
               \land(z=a-b\lor z=b-a)\big),\\
 \mathrm{Max}(x)&:=\exists z,r\,\Big(\mathrm{Diff}(x,z)\land r>0\ \land\\[-2mm]
 &\hspace{12mm}\forall y,w\,\big((\mathrm{Diff}(y,w)\land x-r<y<x+r\land y\ne x)\Rightarrow w<z\big)\Big),\\
 \Phi(u)&:=\forall\epsilon>0\ \forall T\ \exists x,y\,\big(\mathrm{Max}(x)\land \mathrm{Max}(y)\land x>T\land y>T\\
 &\hspace{43mm}\land -\epsilon<x-y-u-u<\epsilon\big).
\end{align*}
Thus $\mathrm{Max}$ selects strict local maxima of the absolute difference. The next lemma explains why $\Phi$ uses two copies of $u$.

\begin{lemma}\label{max}
Let $D$ be twice continuously differentiable on a ray and suppose
\[
 D(x)=K\e^{-\pi x}(a+\sigma\cos(\pi x)+e(x)),\quad
 K>0,\quad \sigma\in\{-1,1\},\quad 1<a<\sqrt2,
\]
where $e,e',e''\to0$. Then $D$ is eventually positive and its strict local maxima form, on a tail, a sequence $2n+\alpha+o(1)$. In particular the formula $2u\in\mathcal D(\operatorname{Max}D)$ defines $\Z$ in $(\A,D)$.
\end{lemma}
\begin{proof}
After division by the positive factor $\pi K\e^{-\pi x}$ the derivative is
\[
 -a-\sigma(\cos(\pi x)+\sin(\pi x))+e'(x)/\pi-e(x).
\]
The periodic part has exactly two simple zeros modulo $2$, one of each crossing direction. In disjoint small neighborhoods of these zeros its derivative has fixed sign and is bounded away from zero. Off the neighborhoods the periodic part is bounded away from zero. The perturbation tends to zero in $C^1$ on translated periods, so eventually there is exactly one zero in each neighborhood, with the same crossing direction. Shrinking the neighborhoods gives the stated error. Apply Lemma~\ref{extract}.
\end{proof}

\subsection{The differential equation}
Writing $y=y_1+\ii y_2$ for the two components of \cite[(2.5)]{RSS} gives
\[
 x^2y'(x)=(1-\ii)y(x)-x,\qquad x>0.
\]
We use two specific conclusions of that paper. For each solution the real field with restricted analytic functions and the two components of the solution near $0^+$ is o-minimal. All solutions share the asymptotic expansion beginning with $x/(1-\ii)+O(x^2)$. Set $z(t)=y(1/t)$. Then
\[
 z'=(-1+\ii)z+1/t,\qquad z_C=z_0+C\e^{(-1+\ii)t},\quad C\in\mathbb C.
\]
Here $z_0$ is any fixed solution. For example, with $w=(1-\ii)t$ take $z_0(t)=\e^{-w}\operatorname{Ei}(w)$ on the principal branch, as follows from $\operatorname{Ei}'(w)=\e^w/w$. Substituting the expansion into the differential equation gives $z_0'=O(t^{-2})$. Repeated differentiation of the equation gives $z_0^{(j)}=O_j(t^{-2})$ for every fixed $j\ge1$. In particular, with
\[
 B(t)=t+\operatorname{Re}z_0(\pi t)
\]
we have $B(t)=t+1/(2\pi t)+O(t^{-2})$, $B'=1+O(t^{-2})$ and $B^{(j)}=O_j(t^{-2})$ for $j\ge2$.

\paragraph{A crossing construction.}
For comparison, put $U_C(t)=t+\operatorname{Re}z_C(\pi t)$. For $C\ne D$ the difference $d=U_C-U_D$ equals $R\e^{-\pi t}\cos(\pi t+\alpha)$ for some $R>0$. Its zeros form a tail of a translate of $\Z$. Their difference set is $\Z$; the same applies to the fixed points of $U_C^{-1}\circ U_D$ on a sufficiently restricted domain. All trajectories can be taken on increasing tails.

For general increasing trajectories $F,G$ with difference $d$, suppose $d(t)=0$ implies $d(t+1)=0$, and $d(t)d(t+1)<0$ otherwise. Write $F(t)=G(s)$. If $d(t)>0$ then $s>t$ and
\[
 f(F(t))=F(t+1)<G(t+1)<G(s+1)=g(F(t)).
\]
The inequalities reverse for $d(t)<0$ and equality holds for $d(t)=0$. For $U_C,U_D$, $d(t+1)=-\e^{-\pi}d(t)$. Their time-one maps thus coincide on a tail exactly at $U_C(n+\beta)=n+\beta+o(1)$. Lemma~\ref{extract} gives the integers. This coincidence-set argument does not apply to disjoint graphs.

\subsection{A family with no crossings}
\begin{proof}[Proof of parts 1--3 and the integer assertion for the transition of Theorem~\ref{main}]
Choose $\lambda=6/5$, $r=\e^{-\pi}$ and put
\[
 B_c(t)=B(t)+cV(t),\qquad V(t)=\e^{-\pi t}(\lambda+\cos(\pi t)).
\]
Use $F_c=B_c$ on a sufficiently large common ray. Indeed the estimates for $B$ hold uniformly for $B_c$ on $0\le c\le1$. As $B_c=t+\operatorname{Re}z_c(\pi t)+c\lambda\e^{-\pi t}$, each $B_c$ is definable with parameters in the Pfaffian closure of its own o-minimal structure from \cite{RSS}. This closure is o-minimal and contains the exponential by \cite{Speiss}. Only a tail is needed; a compact intervening analytic segment can be included using restricted analytic functions. No joint definability in $c$ is used for this conclusion.

Write $T_c=B_c^{-1}$ and $f_c(x)=B_c(T_c(x)+1)$. Take a common right ray in the ranges and restrict all maps to it. Each maps the ray into itself and is definable in the same individual expansion. By implicit differentiation, at $t=T_c(x)$,
\begin{equation}\label{param}
 \partial_c f_c(x)=V(t+1)-R_c(t)V(t),\qquad
 R_c(t)=B_c'(t+1)/B_c'(t).
\end{equation}
The differentiation here is ordinary real analysis of a jointly analytic expression. Uniformly in $c$, $R_c-1$ and its first two derivatives tend to zero, by the bounds through order three. Also $T_c(x)-x=O(x^{-1})$, $T_c'=1+O(x^{-2})$, $T_c''=O(x^{-2})$ by inverse differentiation. In particular $\e^{\pi(x-T_c(x))}-1$ and $\cos(\pi T_c(x))-\cos(\pi x)$ tend to zero together with their first two derivatives. Thus \eqref{param} gives
\[
 -\e^{\pi x}\partial_c f_c(x)
 =\lambda(1-r)+(1+r)\cos(\pi x)+o_{C^2}(1),
\]
where $o_{C^2}(1)$ means that the function and its first two derivatives vanish at infinity uniformly in $c$. Integrating over $[c,d]$ gives
\[
 f_c(x)-f_d(x)=(d-c)(1+r)\e^{-\pi x}
 \left(\lambda\frac{1-r}{1+r}+\cos(\pi x)+o_{C^2}(1)\right).
\]
The error is an average, still uniform even for arbitrarily close indices. Since $0<r<1/11$, the constant in parentheses lies strictly between $1$ and $\sqrt2$. Increasing the common lower endpoint once gives strict separation for all $c<d$. By Lemma~\ref{max} applied to $|f_c-f_d|$, $\Phi$ defines $\Z$. Finally, $T_c(x)=x+o(1)$ gives the displacement assertion. We chose $\lambda=6/5$ to obtain both separation and the direct maxima test $\Phi$. Once multiplication is available, Proposition~\ref{ratio} can recover the integers from the time-one difference for any $\lambda>1$, but the separation estimate also needs $\lambda(1-r)>1+r$.

For the transition, $H=B_c^{-1}\circ B_d$ satisfies $H(t)>t$ and $H(t)-t=o(1)$. Implicit differentiation gives $H'\to1$ and $H''\to0$. From
\[
 H(t)-t=\frac{(d-c)V(t)}
 {\int_0^1 B_c'(t+u(H(t)-t))\dd u}
\]
the denominator tends to one with its first two derivatives tending to zero. Lemma~\ref{max} applies to $H-\id$ with constant $\lambda$. This gives the integer assertion for the transition. Section~\ref{half} proves the remaining assertions.
\end{proof}
\subsection{Ordinary multiplication from a single graph}
Poston \cite{Poston} established a multiplication criterion for o-minimal expansions of the additive reals. The growth dichotomy of Miller and Starchenko \cite{MS} also gives multiplication in our power-decay examples. We give a direct formula to ensure uniformity across the family. Its basic hypothesis concerns ratios of increments and requires no o-minimality.

\begin{prop}[Matching increments]\label{power}
Let $\varphi$ be continuous on a right ray and write
$\delta_s(x)=|\varphi(x+s)-\varphi(x)|$. Assume that $\delta_1$ is eventually positive, tends either to zero or to $+\infty$, and
\[
 \lim_{x\to\infty}\frac{\delta_s(x)}{\delta_1(x)}=s
 \qquad(s>0).
\]
One formula defines ordinary multiplication without parameters in $(\A,1,\varphi)$ for all such $\varphi$.
\end{prop}
\begin{proof}
\textit{The analytic cut.} For $s,t,r>0$ use the following relation with $x,x+1,x+s,x+r,y,y+1,y+t$ in the domain:
\[
 L(s,t,r)\ \Longleftrightarrow\
 \exists T\ \forall x,y>T\
 \big(\delta_1(y)=\delta_s(x)\ \Rightarrow\ \delta_r(x)<\delta_t(y)\big).
\]
Matches exist arbitrarily far out in both variables. Given a sufficiently large $Y$, if $\delta_1\to0$, choose arbitrarily large $x$ with $0<\delta_s(x)<\delta_1(Y)$. If $\delta_1\to+\infty$, choose arbitrarily large $x$ with $\delta_s(x)>\delta_1(Y)$. Both choices follow from the ratio hypothesis. In either case continuity and the limit of $\delta_1$ give a matching $y>Y$.

Along all matches with $\min(x,y)\to\infty$,
\[
 \frac{\delta_t(y)}{\delta_1(x)}
 =\frac{\delta_t(y)}{\delta_1(y)}
   \frac{\delta_s(x)}{\delta_1(x)}\longrightarrow ts,
 \qquad \frac{\delta_r(x)}{\delta_1(x)}\longrightarrow r.
\]
Consequently $L$ holds for $r<st$ and fails for $r>st$. Its value at equality is immaterial. Thus $st=\sup\{r>0:L(s,t,r)\}$.

\textit{Definability.} Each increment in $L$ is an absolute difference, expressible using the graph, order and addition. The assertion that $z$ is this supremum is
\[
 \forall r>0\,(L(s,t,r)\Rightarrow r\le z)
 \quad\land\quad
 \forall v<z\ \exists r>0\,(L(s,t,r)\land v<r).
\]
Handle zero and negative inputs by addition and order. The ratios occur only in the verification.
\end{proof}

The divergent case includes $\varphi(x)=x^2$ and $\varphi(x)=x\log x$ by the mean value theorem.

\paragraph{Power decay.}
Suppose $w$ is individually o-minimal and $w(x)\sim Kx^{-p}$ for $p>0$, $K\ne0$. Then $w'(x)\sim-pKx^{-p-1}$. Indeed, $w$ is eventually differentiable with monotone derivative. Bound $w'(x)$ between the secant slopes on $[(1-\epsilon)x,x]$ and $[x,(1+\epsilon)x]$, multiply by $x^{p+1}$ and let first $x\to\infty$ and then $\epsilon\downarrow0$. Thus $\delta_s(x)\sim sp|K|x^{-p-1}$ by the mean value theorem, so Proposition~\ref{power} applies to a continuous tail. Its formula ignores bounded initial segments.

For comparison, replacing $w$ by $|w|$ gives a decreasing positive tail $v$. The function $v^{-1}(v(x)-v(x+1))\sim p^{-1/p}x^{1+1/p}$ rules out the linear alternative in \cite{MS} for $(\A,1,w)$. Any ordered field multiplication compatible with ordinary addition, order and unit agrees with the usual one by rational approximation.

\begin{proof}[Proof of part 4 of Theorem~\ref{main}]
Recover order from the domain and $1$ as the unique limit of $f_c(x)-x$. Write $\beta=1/(2\pi)$. By the preceding derivative estimate applied to $B_c(t)-t\sim\beta/t$, the unit difference at $t=T_c(x)\sim x$ gives
\[
 w(x)=x+1-f_c(x)=(B_c(t)-t)-(B_c(t+1)-(t+1))\sim\beta x^{-2}.
\]
Applying the power-decay argument to $w$ recovers multiplication uniformly. Part 3 now supplies the full structure $(\R;+,\cdot,\Z)$. Its definable sets with parameters are exactly the projective sets \cite[Exercise 37.6]{Kechris}. Conversely the two graphs are Borel, being continuous graphs on a ray. Starting from Borel atomic relations, each first-order formula uses only finitely many Boolean operations and projections, hence gives a projective set.
\end{proof}

\subsection{What the smooth decomposition already gives}\label{smooth}
Set $u(x)=\exp(-\pi/x)(6/5+\cos(\pi/x))$ for $x>0$ and zero otherwise. Each right derivative tends to zero at the origin by exponential decay. Write $u=g_1+g_2$ on $[-1,1]$ by \cite[Theorems 1 and 2(1)]{RSW}. The separately o-minimal smooth trajectories
\[
 F(t)=t+g_1(1/t)-g_1(0),\qquad G(t)=t-g_2(1/t)+g_2(0)
\]
satisfy $F-G=V$. Both differ from $t$ by $O(t^{-1})$, with derivatives of the corrections through orders one to three of size $O(t^{-2})$ by the chain rule. Taking $B=G$ in \eqref{param} and integrating from zero to one therefore gives the same separation and formula $\Phi$ for the two endpoint maps. This computation uses only smoothness of $G+cV$ for intermediate $c$. The decomposition alone gives no guarantee of analyticity or of individual o-minimality at intermediate indices.

Each of these two maps separately recovers multiplication. The summands belong to quasianalytic classes. If $g_1-g_1(0)$ were flat at zero, so would be $g_2-g_2(0)$ since $u$ is flat. Both would be locally constant, a contradiction. Hence $F(t)-t\sim Kt^{-p}$ for some integer $p\ge1$ and $K\ne0$. Taking the unit difference as above gives $x+1-f(x)\sim pKx^{-p-1}$. The same holds for $G$ with its own leading coefficient. Each graph yields $1$ by the displacement limit. Proposition~\ref{power} applies to each, and the pair has the same projective-set conclusion as in Theorem~\ref{main}.

\subsection{Multiplication from the transition alone}\label{half}
We finish Theorem~\ref{main} for $H=B_c^{-1}\circ B_d$, $c<d$. Write $D=H-\id$. Lemma~\ref{max} has already supplied $\Z$ and hence $1$. Proposition~\ref{power} does not apply directly to $D$: along $t=2n$ the ratio $|D(t+2)-D(t)|/|D(t+1)-D(t)|$ tends to $(1-r^2)/(1-r(\lambda-1)/(\lambda+1))\ne2$, where $r=\e^{-\pi}$. Instead we use the time needed for $D$ to halve at even integers.

\begin{lemma}\label{halving}
For all large integers $n$, there is a unique $u_n\in(0,1/2)$ satisfying
\[
 D(2n+u_n)+D(2n+u_n)=D(2n).
\]
The sequence has a limit $u_*$ and $u_*-u_n\sim Cn^{-3}$ for some $C>0$.
\end{lemma}
\begin{proof}
Write $\beta=1/(2\pi)$. Apply the secant estimate of Section~2.3 first to $B_c(t)-t\sim\beta/t$ and then to $B_c'(t)-1$. Individual o-minimality gives the required eventual monotonicity of each derivative. Thus
\[
 B_c'(t)-1\sim-\beta t^{-2},\qquad B_c''(t)\sim2\beta t^{-3}.
\]
Write $D(t)=(d-c)V(t)\Psi(t)$. By the integral formula in Section~2.2,
\[
 \Psi(t)=1/B_c'(t)+O(\e^{-\pi t}),\qquad \Psi(t)\to1,\quad \Psi'(t)\to0.
\]
Indeed the integration interval has length $D(t)=O(\e^{-\pi t})$ in the argument of $B_c'$, and $B_c''$ is bounded. Integrating $(1/B_c')'\sim-2\beta t^{-3}$ over a bounded shift gives, uniformly for $0\le u\le1/2$,
\[
 \frac{D(2n+u)}{D(2n)}
 =W(u)\left(1-\frac{2\beta u}{(2n)^3}+o(n^{-3})\right),
 \qquad W(u)=\e^{-\pi u}\frac{\lambda+\cos(\pi u)}{\lambda+1}.
\]
The left side also tends to $W$ in $C^1$ by the bounds on $\Psi,\Psi'$. Now $W(0)=1$, $W(1/2)<1/2$ and $W'<0$ throughout this interval. This proves existence, uniqueness and convergence to the root $W(u_*)=1/2$. The mean value theorem gives
\[
 u_*-u_n\sim \frac{\beta u_*}{8|W'(u_*)|}\,n^{-3}.
\]
Only the halving equality and an ordinary limit are needed to define $u_n,u_*$.
\end{proof}

We next isolate the coding step used here and in Proposition~\ref{equiv}. Convergence to an actual code forces convergence of the decoded values.

\begin{lemma}[Coding by isolated values]\label{coding}
Let $\mathcal M$ expand $\A$. Suppose that, allowing parameters, $\mathcal M$ defines $\Z$, every compact set in every finite dimension, and a bounded injection $j:\mathbb N\to\R$ whose image has each of its points isolated. Here $\mathbb N=\Z_{\ge0}$. Then $\mathcal M$ defines ordinary real multiplication. If $\Z$ is definable without parameters, so is multiplication.
\end{lemma}
\begin{proof}
\textit{Closure of the encoded graph.}
For $x\ge0$ put $\iota(x)=(j(\lfloor x\rfloor),x-\lfloor x\rfloor)$. This bounded injection need not be continuous. Its inverse on its image is continuous: if $\iota(x_i)\to\iota(x)$, isolation and injectivity force $\lfloor x_i\rfloor=\lfloor x\rfloor$ eventually, and the fractional parts converge. Form the compact set
\[
 \mathcal C=\overline{\{(\iota(x),\iota(y),\iota(xy)):x,y\ge0\}}\subseteq\R^6.
\]
For $x,y,z\ge0$ we have
\[
 (\iota(x),\iota(y),\iota(z))\in\mathcal C\quad\Longleftrightarrow\quad z=xy.
\]
Indeed any sequence of encoded graph points converging to this triple decodes to a sequence of graph points converging to $(x,y,z)$. Ordinary multiplication is continuous. The converse follows from inclusion in the closure.

\textit{Definition and parameter removal.}
The preceding construction specifies $\mathcal C$ externally. The hypotheses give formulas for $\mathcal C$ and $j$, and the floor is definable from $\Z$ and order. The displayed equivalence and the sign rules now define multiplication with parameters. If $\Z$ is parameter-free definable, so is $1=\min\Z_{>0}$. Replace all auxiliary parameters, including those for $j$ and $\mathcal C$, by variables. Require the resulting ternary relation to be the graph of a total operation making $(\R;<,+,0,1)$ an ordered field with that multiplication. These are first-order conditions. A witnessing tuple exists, and every such operation agrees with ordinary multiplication first on rational inputs and then everywhere by order and rational approximation. Existential quantification of the tuple gives a parameter-free definition.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
\textit{A dense set with a definable ordering of type $\omega$.}
Put $\zeta_n=u_*-u_n$. Choose a bounded open interval $I$ on which $D''$ has constant nonzero sign and $0<|D'|<1$. Such intervals occur near arbitrarily late strict maxima: $D$ is analytic and nonconstant, and the derivative vanishes at each maximum. Shrink $I$ so that the same inequalities hold on a neighborhood of its closure. Fix $\eta>0$ such that $\overline I+[0,\eta]$ lies in that neighborhood and use only indices with $0<\zeta_n<\eta$. Parameters are allowed for this step.

For sufficiently large integers $m>n$ select the solution $v\in I$, when it exists, of
\[
 |D(v+\zeta_n)-D(v)|=\zeta_m .
\]
There is at most one since $D'(v+\zeta_n)-D'(v)$ has the strict sign of $D''$ and $D(v+\zeta_n)-D(v)$ has the strict sign of $D'$. Dividing by $\zeta_n$ in the proof, the left side tends uniformly to $|D'(v)|$. For any $v_0\in I$ take $n,m\to\infty$ with $n/m\to |D'(v_0)|^{1/3}$. Then $\zeta_m/\zeta_n\to |D'(v_0)|$, so by strict monotonicity and continuity solutions exist eventually and tend to $v_0$. Order the resulting dense set by the lexicographically first witness $(m,n)$ for each point. Every witness has finitely many predecessors, giving order type $\omega$.

The function $D$ is non-affine and $C^2$. The field-type criterion of \cite[Fact 1.1]{HW}, based on \cite[Section~3]{MPP}, and the dense-order criterion \cite[Fact 1.3]{HW} now give type C: every compact subset of every finite-dimensional real space is definable with parameters. Alternatively, the map from witnessing integer pairs to their solutions has discrete domain and somewhere dense image, so \cite[Fact 3.3]{Wals} gives all bounded Borel sets.

\textit{Application of Lemma~\ref{coding}.}
Choose an integer $n_0>0$ such that $j(k)=D(2(k+n_0))$ decreases strictly to zero for $k\in\mathbb N$. This is possible since the values are positive and successive ratios tend to $\e^{-2\pi}$ by the formula for $D$ in Lemma~\ref{halving}. Each value is isolated in the image. Since $\Z$ is parameter-free definable, Lemma~\ref{coding} gives ordinary multiplication without parameters. As $H$ has a Borel graph, the projective-set conclusion follows as for the pair. No uniform choice of the compact-set formula across transitions is asserted.

\end{proof}
\paragraph{Related methods.}
The proof of \cite[Theorem 3.9(1)]{FHW} also takes the closure of a graph over isolated values to recover a dense set with a definable ordering of type $\omega$. Here the integer part of each real is coded by an isolated value, while the fractional part is retained. For a different recovery of multiplication from addition, integers and multiplication by a nonquadratic irrational, see \cite[Theorem B]{HT}. The use of the slowly decreasing scale $\zeta_n$ can also be compared with the Assouad dimension argument in \cite[proof of Corollary 5.2]{Fractals}. Our proof uses ratios of samples and does not require monotonicity of $\zeta_n$.

\section{Transitions and the limits of increment tests}\label{growth}
For a continuous strictly increasing unbounded $H$ on a ray, put
\[
 \Del_s H(t)=H(t+s)-H(t),\qquad
 \Lambda(H)=\{s:\lim_{t\to\infty}\Del_s H(t)\text{ exists in }\R\}.
\]
This is parameter-free definable in $(\A,H)$. For example, convergence to a quantified $v$ is expressed by
$\forall\epsilon>0\ \exists T\ \forall t>T,\ |\Del_sH(t)-v|<\epsilon$,
with the domain conditions included. Throughout, statements about a limit of a named function are expressed this way, not by quantifying over sequences.

For drift asymptotic to a nonconstant continuous $1$-periodic function, \cite[Lemma 6.1]{Kato} identifies the positive shifts with limiting increment equal to the shift. The next dichotomy allows any finite unit limit, assumes no periodic profile and includes convergence for all shifts.

\begin{prop}\label{increment}
Suppose $\Del_1H(t)\to c$ is finite. Either $\Del_sH(t)\to cs$ for every $s$, or $\Lambda(H)=m^{-1}\Z$ for a positive integer $m$. In the latter case $(\A,H)$ defines $\Z$ without parameters.
\end{prop}
\begin{proof}
The identity $\Del_{s+r}H(t)=\Del_s H(t+r)+\Del_rH(t)$ and the corresponding identity for negation show that $\Lambda$ is a group and the limit $\ell$ is additive there. It is monotone. For $s\in\Lambda$ and $n\ge1$,
\[
 \lfloor ns\rfloor c\le n\ell(s)\le(\lfloor ns\rfloor+1)c,
\]
so $\ell(s)=cs$. If $\Lambda$ is dense, squeezing $s$ between group elements proves convergence everywhere. Otherwise the positive infimum of its positive elements is attained, since differences of sufficiently close elements must vanish. This generator divides $1$ in the group, giving $\Lambda=m^{-1}\Z$. Its image under $m$ additions is $\Z$. The integer $m$ is a length of formula, not a named parameter. This last argument need not be uniform in $H$.
\end{proof}

For example if $H(t)=t+P(t)+o(1)$ with $P$ continuous, nonconstant and $1$-periodic, then $\Lambda(H)=\Per(P)$. Indeed the periodic difference must be constant to converge and its integral over a period is zero. The same test works after adding $\log t$, even though the discrepancy from the identity is then unbounded. In the notation of the introduction, $H=A\circ G$ gives
\[
 \Del_sH(t)-s=A(g^{[s]}(G(t)))-A(f^{[s]}(G(t))).
\]
Hence convergence of the right side to zero for $s=1$ and failure to tend to zero for some $0<s<1$ suffice. When $A$ is $C^1$, the unit condition follows if $|g(x)-f(x)|\sup_{[f(x),g(x)]} A'\to0$, with the endpoints taken in either order. If $A$ is eventually concave and $g(x)\ge f(x)>x$, then
\[
 0\le A(g(x))-A(f(x))\le\frac{g(x)-f(x)}{f(x)-x}
\]
by decreasing secant slopes and $A(f(x))-A(x)=1$.

\subsection{A rigidity theorem for two separate structures}
Write $\exp^{\circ 0}=\id$. The next theorem requires no o-minimality hypothesis on the joint expansion.
\begin{theorem}\label{rigidity}
Let $F,G$ be individually o-minimal, continuous increasing homeomorphisms between right rays. Suppose at least one is eventually bounded above by $\exp^{\circ k}(t^M)$ for a fixed integer $k\ge0$ and real $M>0$. If $H=F^{-1}\circ G$ satisfies $H(t)/t\to c\in(0,\infty)$, then for every fixed $j\ge0$ the transition is $C^j$ on a sufficiently late ray and
\[
 (H(t)-ct)^{(j)}=o(t^{1-j}).
\]
In particular $\Del_{s(t)}H(t)/s(t)\to c$ whenever $s(t)=o(t)$ is eventually nonzero.
\end{theorem}
\begin{proof}
\textit{Step 1. Separate derivative bounds.} Both $H$ and its inverse have eventual linear upper bounds. Using $G=F\circ H$ and $F=G\circ H^{-1}$ increases $M$ if necessary and gives the same type of bound for both. Put $U=\log^{\circ k}\circ F$ and $V=\log^{\circ k}\circ G$. On sufficiently late tails these are unbounded and polynomially bounded above. They are definable in their respective Pfaffian closures \cite{Speiss}. Only the two individual functions have polynomial bounds here. For each fixed order, o-minimal monotonicity and $C^p$ cell decomposition \cite{vdD} give eventual differentiability to that order and eventual monotonicity of each derivative. In particular $U',V'$ are eventually positive.

For $W=U,V$ the definable ratio $tW''/W'$ has an extended real limit. A limit of $+\infty$ would imply $W''/W'>N/t$ eventually for every $N$, forcing growth faster than any power by integration. A limit of $-\infty$ would imply $W'=O(t^{-2})$, contradicting unboundedness. Consequently
\begin{equation}\label{log}
 |\log W'(y)-\log W'(x)|\le C|\log(y/x)|
\end{equation}
for large $x,y$. Also for each $j\ge1$,
\begin{equation}\label{derbound}
 |W^{(j)}(t)|=O(W'(t)t^{1-j}).
\end{equation}
Indeed, given the estimate at $j$, monotonicity bounds $W^{(j+1)}(t)$ between the two adjacent secant slopes of $W^{(j)}$ on $[t/2,t]$ and $[t,2t]$, in either order. Equation~\eqref{log} compares all needed values of $W'$.

\textit{Step 2. Passage to the first derivative.} Since $H'=V'/(U'\circ H)$, \eqref{log} implies $H'(y)/H'(t)\to1$ whenever $y/t\to1$, using $H(y)/H(t)\to1$. Put $e(t)=\sup_{x\ge t}|H(x)/x-c|$, $\eta=(e(t)+1/t)^{1/2}$ and $y=(1+\eta)t$. The secant slope of $H$ on $[t,y]$ is $c+O(e(t)/\eta)$. The mean value theorem and the derivative ratio now yield $H'(t)\to c$. The auxiliary supremum is used only in the proof.

\textit{Step 3. Higher derivatives and rescaling.} Differentiating $U(H)=V$ inductively gives $H^{(n)}=O(t^{1-n})$. Indeed after isolating $U'(H)H^{(n)}$ the other composite terms have the form
\[
 C U^{(j)}(H)\prod_{\nu=1}^j H^{(i_\nu)},\qquad
 j\ge2,\quad i_\nu\ge1,\quad\sum i_\nu=n .
\]
By induction and \eqref{derbound} each is $O(U'(H)t^{1-n})$, as is $V^{(n)}$ because $V'/U'(H)$ stays bounded. On $[1,2]$ the functions $H(tx)/t-cx$ tend uniformly to zero and have bounded derivatives through every fixed order on a sufficiently late tail. Applying Arzel\`a--Ascoli through order $j$ using the bound at order $j+1$ gives convergence to zero in $C^j$: every subsequence admits a further subsequence with this limit. Evaluate at $x=1$. The final assertion follows from the mean value theorem.
\end{proof}

\begin{cor}
Let $F,G$ be individually o-minimal increasing homeomorphisms between right rays and put $H=F^{-1}\circ G$. If $\Del_1H\to c>0$, the second alternative of Proposition~\ref{increment} forces both trajectories to exceed every fixed iterate of the exponential eventually.
\end{cor}
\begin{proof}
Summing unit increments and using monotonicity between consecutive integers gives $H(t)/t\to c$. A finite iterated exponential bound would now contradict Theorem~\ref{rigidity}. Each trajectory can be compared with a fixed iterated exponential in its own Pfaffian closure, so the sign of the difference is eventually constant.
\end{proof}
Theorem~\ref{main} shows why this is a statement about the increment test rather than an obstruction to defining $\Z$.

\subsection{Transitions between exponential Abel coordinates}
Put $E_r(x)=\exp(x)-r$. For $r\le1$ and analytic Abel coordinates with positive derivative on $(0,\infty)$, Chernikov, Kaplan and Padgett prove individual o-minimality on $[1,\infty)$ and incompatibility unless parameters agree and the difference is constant \cite[Theorems 1.1, 8.3 and Corollary 8.4]{CKP}.

For arbitrary real parameters, \cite[Theorem 6.6]{Kato} already proves asymptotic periodicity, nowhere analyticity of the limiting profile for unequal parameters, and definability of $\Z$ over the field with both coordinates. Its proof also identifies the positive period group. We record the consequence for the transition alone. Repeated addition replaces the field rescaling used there.

\begin{cor}\label{abelpair}
Let $p,q\in\R$. Let $A,B$ be real analytic functions with positive derivatives on open right rays invariant under $E_p,E_q$, respectively, satisfying $A\circ E_p=A+1$ and $B\circ E_q=B+1$. Unless $p=q$ and $A-B$ is constant on a tail, $(\A,H)$ defines $\Z$ without parameters for $H=A\circ B^{-1}$ restricted to a right ray.
\end{cor}
\begin{proof}
By the half-line theorem of \cite[Theorem 6.6]{Kato}, $H(t)=t+P(t)+o(1)$ with $P$ continuous and $1$-periodic. For $p\ne q$ it is nowhere real analytic, hence nonconstant. For $p=q$, $H(t+1)=H(t)+1$ on a tail, so $P=H-\id$ there by taking integer translates. It is then real analytic and nonconstant under the stated exclusion. Thus $\Lambda(H)=\Per(P)=m^{-1}\Z$ by Proposition~\ref{increment} and the discussion following it. Adding a group element to itself $m$ times gives the required image. This formula may depend on $m$.
\end{proof}

\begin{prop}[Two regimes for Abel transitions]\label{regimes}
Under the hypotheses of Corollary~\ref{abelpair}, exclude the constant-difference case there. If $p=q$, $(\A,H)$ is locally o-minimal and defines neither real multiplication nor multiplication on $\mathbb N$, even with parameters. If $p\ne q$, $(\A,H)$ is not locally o-minimal.
\end{prop}
\begin{proof}
When $p=q$, analyticity extends the identity $H(t)=t+P(t)$ from a tail to the entire specified ray. Since $P$ is analytic on a neighborhood of $[0,1]$, the bounded graph of $P|_{[0,1]}$ is definable in $\R_{\mathrm{an}}$. On writing $t=k+u$ with $k\in\Z$ and $0\le u<1$, we have $P(t)=P(u)$. Thus $H$ is definable with parameters in the expansion of $\A$ by this bounded graph and $\Z$. Before adjoining $\Z$ this expansion is an o-minimal reduct of the restricted analytic field. By Edmundo's structure theorem \cite{Edmundo} in the form of \cite[Fact 2.1]{Wals}, this reduct has no poles and only rational global scalars. By \cite[Proposition 2.4]{Wals}, after adjoining $\Z$ it is locally o-minimal and every definable subset of $\Z^j$ is Presburger definable. Indeed, in the decomposition there into integer translates of subsets of $[0,1)^j$, only the pieces containing the zero fractional vector contribute integer points. These properties pass to our reduct. Real multiplication would define $\{1/n:n\ge1\}$ near zero, and multiplication on $\mathbb N$ would define the squares, contradicting eventual periodicity of unary Presburger sets.

For $p\ne q$, the set of values $H(n+1)-H(n)-1$ for all sufficiently large integers $n$ is definable by Corollary~\ref{abelpair}. The values tend to zero by the periodic asymptotics. They never vanish: writing $x=B^{-1}(n)$, they equal $A(E_q(x))-A(E_p(x))$, which has strict sign. The resulting countable set accumulates at zero, contradicting local o-minimality.
\end{proof}

\begin{prop}[Reduction for unequal parameters]\label{equiv}
In Corollary~\ref{abelpair} suppose $p\ne q$. The following conditions on $(\A,H)$ are equivalent, allowing real parameters.
\begin{enumerate}
\item Ordinary multiplication on $\R$ is definable.
\item Every compact subset of every $\R^k$ is definable.
\item There is a definable set dense in a nonempty open interval and admitting a definable ordering of order type $\omega$.
\end{enumerate}
If these conditions hold, multiplication is definable without parameters.
\end{prop}
\begin{proof}
Corollary~\ref{abelpair} supplies $\Z$ without parameters. Hence (1) implies (2) by \cite[Exercise 37.6]{Kechris}. The implication (2) to (3) is \cite[Theorem 3.9(1)]{FHW}. Conversely $H$ is analytic and non-affine: its drift is bounded on a tail and asymptotic to a nonconstant periodic function. Thus \cite[Facts 1.1 and 1.3]{HW} give (3) to (2).

To deduce (1) from (2) we construct the injection in Lemma~\ref{coding}. For all sufficiently large $y$ there are constants $a,b>0$ with
\[
 a y^{-2}\le A'(y)\le b y^{-1}.
\]
Indeed $A'(E_p(x))=\e^{-x}A'(x)$ bounds $A'$ above by its maximum on a late fundamental interval $[R,E_p(R)]$ and then gives the upper estimate. Also $E_p(x)^2\e^{-x}\ge x^2$ eventually. Thus $y^2 A'(y)$ is bounded below by its positive minimum on that fundamental interval, after increasing $R$ if needed, since the forward images cover the tail.

For integers $n$ large put $x_n=B^{-1}(n)$ and $d_n=|H(n+1)-H(n)-1|$. As $d_n=|A(E_q(x_n))-A(E_p(x_n))|$, the mean value theorem on an interval of length $|p-q|$ gives constants $a_1,b_1>0$ with
\[
 a_1\e^{-2x_n}\le d_n\le b_1\e^{-x_n},\qquad
 \frac{d_{n+1}}{d_n}\le \frac{b_1}{a_1}\exp(2x_n-x_{n+1})\to0,
\]
because $x_{n+1}=\e^{x_n}-q$. Thus $j(k)=d_{k+n_0}$ is a definable strictly decreasing positive null sequence for a suitable integer $n_0$. Only $H$ and the recovered integers enter its definition. Lemma~\ref{coding} now gives the parameter-free conclusion.
\end{proof}

This leaves the existence of the dense ordered set open. For fixed $k\ge1$ we have $d_{n+k}/d_n\to0$, so the ratios with later indices cannot approximate arbitrary slopes as in Section~\ref{half}. The notion of fast growth in \cite{FM} is relative to a base structure. We use no tameness conclusion from the decay estimate alone.

\paragraph{The role of analyticity.}
The error estimate in the proof of \cite[Section~6]{Kato} uses only $C^1$ regularity. The identity $A'(E_p(x))=\e^{-x}A'(x)$ bounds $A'$ on successive images of a late fundamental interval and then gives $A'(y)=O(1/y)$. For $x=B^{-1}(t)$ and $D=H-\id$,
\[
 D(t+1)-D(t)=A(E_q(x))-A(E_p(x))=O(\e^{-x}).
\]
As $B^{-1}(t+n)\ge x+n$ on a tail, summation gives $D(t)=P(t)+O(\e^{-x})$ with $P(t)=\lim_n D(t+n)$. Analyticity enters in excluding a constant profile for unequal parameters.

\paragraph{Walker's smooth example.}
For example, Walker's smooth conjugacy $h$ satisfies $h(\e^x)=\e^{h(x)}-1$ and $0<h(x)-x<\e^{-x}$ \cite{Walker,Kato}. It has positive derivative on a tail. Indeed, put $\ell(y)=\log(1+y)$ and $h_n=\ell^{\circ n}\circ\exp^{\circ n}$. Walker's construction gives $h_n\to h$ and $0\le h_n(x)-x\le h(x)-x$ by monotonicity in $n$. Differentiating $h_n=\ell\circ h_{n-1}\circ\exp$ yields
\[
 \log h_n'(x)=-\sum_{j=0}^{n-1}
 (h_{n-j}(\exp^{\circ j}(x))-\exp^{\circ j}(x)).
\]
For large $x$ the sum in absolute value is bounded by $\sum_{j\ge0}\e^{-x-j}$. The resulting uniform positive lower bound on secant slopes passes to $h$. Take an analytic Abel coordinate $g$ for $E_1$ as in \cite[Example 1.6]{CKP}. Then $g\circ h$ is a smooth Abel coordinate for $E_0$, and $(g\circ h)(x)-g(x)\to0$ by the derivative bound above. The limiting profile is zero. This shows failure of the nonconstancy argument in the smooth setting, without deciding whether that transition defines $\Z$ by other means.

\paragraph{Why the growth hypothesis matters.}
Take the Abel coordinate $A_*$ for $x\mapsto\exp(x)-1$ of \cite[Example 1.6]{CKP} and put $h(t)=t+\epsilon\sin(2\pi t)/(2\pi)$ with $0<\epsilon<1$. Since $h'>0$ and $h(t+1)=h(t)+1$, both $A_*$ and $h\circ A_*$ are real analytic Abel coordinates with positive derivatives. By \cite[Theorem 1.1]{CKP} their restrictions to $[1,\infty)$ are separately o-minimal. Put $F=(h\circ A_*)^{-1}$ and $G=A_*^{-1}$ on the corresponding rays. Then $H=h$ on a tail, so $H(t)/t\to1$ but $H'$ has no limit and $\Lambda(H)=\Z$. Both time-one maps are the same. Thus the transition detects information absent from the pair of time-one maps.

\section{Recovering periodic information at small amplitude}
Here the language is the ordered real field with a single named continuous function $D$ on a ray. Suppose
\begin{equation}\label{amp}
 D(t)=a(t)(P(t)+o(1)),\qquad a(t)>0,\quad a(t)\to0,
\end{equation}
with $P$ continuous, periodic and nonconstant. The factors are not named. Without restrictions on $a$ this hypothesis has no definability consequence. Take $D(t)=\e^{-t}$, $P(t)=2+\sin(2\pi t)$ and $a(t)=D(t)/P(t)$. Even $F=t+D$ and $G=t$ belong on a tail to a common o-minimal expansion by \cite{Speiss}.

For any continuous nonconstant periodic function, including a vector-valued one, its period group is a nontrivial proper closed subgroup $\delta\Z$. Once this group is definable without parameters, so is its least positive element $\delta$, and $\delta x\in\delta\Z$ defines $\Z$ over the real field.

\begin{prop}[Translation ratios]\label{ratio}
Assume $a(t+s)/a(t)\to\rho(s)\in(0,\infty)$ locally uniformly in $s$. Then $(\RF,D)$ defines $\Per(P)$ without parameters.
\end{prop}
\begin{proof}
The ratio identity gives $\rho(s+r)=\rho(s)\rho(r)$. On each compact interval the ratios are bounded as functions of $s$ for a sufficiently large fixed $t$ since $a(t+s)\le1$ throughout the interval and the ratio is at most $1/a(t)$. Uniform convergence bounds $\rho$ there, and reflection bounds it away from zero. For $R>0$ put $M_R(t)=\max_{0\le u\le R}|D(t+u)|$. Then $M_R=O(a)$, with a matching lower bound for $R$ at least a period by evaluating where $|P|$ attains its maximum. Define $s$ by the existence of $R,b>0$ such that $M_R$ is eventually positive and
\[
 (D(t+s)-bD(t))/M_R(t)\longrightarrow0.
\]
A period works with $b=\rho(s)$. Conversely the upper bound gives $\rho(s)P(t+s)-bP(t)\to0$. By periodicity it vanishes identically. Comparing maximum absolute values gives $b=\rho(s)$.
\end{proof}
This hypothesis is related to uniform convergence in regular variation \cite{BO}. The proof uses it as an assumption and permits $P$ to vanish on intervals.

\begin{prop}[Multiplicative differences]\label{diff}
Suppose $P>0$ and, for some integer $m\ge1$, $\Del_s^m\log a(t)$ has a finite limit for every fixed $s$. Then $(\RF,D)$ defines $\Per(P)$ without parameters.
\end{prop}
\begin{proof}
Test whether the eventually defined product
\[
 \prod_{j=0}^m D(t+js)^{(-1)^{m-j}\binom mj}
\]
has a strictly positive finite limit. Only integer exponents are used. Taking logarithms in the proof shows that the test is equivalent to constancy of the periodic function $\Del_s^m\log P$. For each $t$, the bounded sequence $\log P(t+ns)$ then has constant $m$th difference. It is a polynomial sequence and hence constant, proving the assertion.
\end{proof}

For the original disjoint-trajectory variant, add $b_1\e^{-\pi t},b_2\e^{-\pi t}$ to $U_C,U_D$ respectively, where $b_1-b_2>R>0$ in the crossing construction. Their transition satisfies $t-H(t)=\e^{-\pi t}(b_1-b_2+R\cos(\pi t+\alpha)+o(1))$ by the mean value theorem. Proposition~\ref{ratio} applies even if the offset is too large for Lemma~\ref{max}. For a different scale, $a(t)=\exp(-t^2)$ satisfies Proposition~\ref{diff} with $m=2$ since $\Del_s^2\log a=-2s^2$.

\subsection{A finite normalization allowing zeros}
Proposition~\ref{diff} recovers the actual period group when $P>0$ and all real steps are available. With only rational steps and possibly whole intervals of zeros, the following construction recovers $\Z$ through the period group of a normalized vector, which may a priori have extra periods.
\begin{theorem}\label{window}
Under \eqref{amp}, suppose that for some $m\ge1$ and every fixed positive rational $h$, $\Del_h^m\log a(t)$ has a finite limit. Then $(\RF,D)$ defines $\Z$ without parameters.
\end{theorem}
\begin{proof}
\textit{Step 1. Choose the window.} Fix a positive rational $h$ smaller than the least period of $P$ and the length of an interval on which $|P|$ is bounded below by a positive constant. Write $v(u)=(u,\ldots,u^m)$ and choose $m+1$ distinct rationals $r_i\in(0,1)$. Let $\mu$ be the barycenter of the $v(r_i)$. By the Vandermonde determinant these vectors are affinely independent. Choose $\tau>0$ so that replacing each $r_i$ by any point within $\tau$ keeps $\mu$ in the simplex interior, by continuity of the barycentric coordinates. Now take $N\ge m+1$ sufficiently large and set $v_j=v(j/N)$. For every phase $t$ the support of
\[
 p(t)=(P(t+jh))_{j=0}^N
\]
contains an index $j$ with $|j/N-r_i|<\tau$ for each $i$. Indeed every block of a fixed number of successive samples spans a full period plus the chosen interval, and the mesh is smaller than its length. Each of the indicated neighborhoods contains such a block for large $N$. Fix one such $N$. Then $\mu$ is interior to the convex hull of the supported $v_j$ uniformly in phase.

\textit{Step 2. Remove polynomial trends.} For any vector $x$ with this interior property let $\eta\in\R^m$ minimize
\[
 \sum_j x_j^2\exp\big(\eta\cdot(v_j-\mu)\big).
\]
The Hessian is positive definite, and the objective is coercive since the supported $v_j-\mu$ surround zero. At the minimizer the tilted squared weights have mean $\mu$. Define $\mathcal N(x)$ by multiplying $x_j$ by $\exp(\eta\cdot v_j/2)$ and dividing by the Euclidean norm of the resulting vector. This map is continuous even at allowed zero coordinates by the implicit function theorem on the gradient. It preserves signs and supports, and is invariant under $x_j\mapsto x_j\exp(Q(j))$ for every real polynomial of degree at most $m$, by absorbing $Q$ into the tilt and constant scale.

The graph of $\mathcal N$ is semialgebraic over the rationals. On the stated domain, take $b_l=\exp(\eta_l/(2N^l))$ and let $c$ absorb the normalization. Require $y_j=c x_j\prod_{l=1}^m b_l^{j^l}$ with $c,b_l>0$, $\sum y_j^2=1$ and $\sum y_j^2v_j=\mu$. The domain is itself semialgebraic, by listing admissible supports. Conversely each positive $b_l$ gives a tilt $\eta_l=2N^l\log b_l$, so the moment equation forces the minimizing tilt. These are polynomial conditions and uniqueness follows from the minimization above. Thus exponentiation is not needed in the definition.

\textit{Step 3. Apply the normalization.} Write $a_j=\log a(t+jh)$. Our hypothesis gives $\Delta^{m+1}a_j=o(1)$ for each possible position in this fixed window, by subtracting consecutive $m$th differences. Newton interpolation at $0,\ldots,m$ gives a polynomial $Q_t$ of degree at most $m$ with $a_j-Q_t(j)=o(1)$ uniformly over the finitely many indices. Consequently after removing $\exp(Q_t(j))$ the observed vector is $p(t)+o(1)$. The compact set of phase vectors lies in the open domain of $\mathcal N$. Thus the corrected vector eventually lies in this domain, as does the original sample vector since correction preserves support. By continuity and invariance,
\[
 U(t):=\mathcal N((D(t+jh))_{j=0}^N)=\mathcal N(p(t))+o(1).
\]
\textit{Step 4. Detect oscillation.} The continuous periodic vector on the right is nonconstant. If $P$ has a zero, the zeroth coordinate detects both a zero and a nonzero value. Otherwise constancy would imply that $(\log|P(t+jh)|)_j$ is a polynomial in $j$ of degree at most $m$ plus a fixed vector. Hence $\Del_h^{m+1}\log|P|$ is constant, forcing $h$ to be a period by the bounded-sequence argument of Proposition~\ref{diff} and the fixed sign of $P$.

The shifts $s$ with $U(t+s)-U(t)\to0$ are precisely the periods of this vector. Extract $\Z$ as above. The choices $h,N,\mu$ use only rational data and finite formula lengths. The resulting definition need not be uniform over all possible profiles.
\end{proof}

\section{Rapid decay and changes of time coordinate}
\begin{prop}\label{rapid}
In \eqref{amp} suppose $a=\exp(-b)$, where $b$ is $C^2$, $b'\to+\infty$ and $b''/(b')^2\to0$. Then $(\RF,D)$ defines the exponential without parameters. If $b$ is parameter-free definable in the exponential field, this structure also defines $\Z$ without parameters.
\end{prop}
\begin{proof}
For $x\ge0$ put $M=x+1$. Test the following condition on $y$: for all $\epsilon,T>0$ there exist $t>T$ and $h>0$ with $D(t)\ne0$ such that $R(u)=D(t+hu)/D(t)$ is defined and positive on $[0,M]$, and
\[
 |R(1)-1/2|<\epsilon,\quad |R(x)-y|<\epsilon,\qquad
 R(v)\le R(u)+\epsilon\quad(0\le u\le v\le M),
\]
\[
 |R(u+v)-R(u)R(v)|<\epsilon\qquad(u,v\ge0,\ u+v\le M).
\]
This is a field formula with $D$.

Choose $t$ tending to infinity along a fixed phase with $P(t)\ne0$ and $h=(\log 2)/b'(t)$. Since $(1/b')'\to0$, we have $1/b'(t+hu)=1/b'(t)+o(h)$ uniformly on this compact interval. Integration gives $b(t+hu)-b(t)=u\log 2+o(1)$ uniformly. The periodic factor with its error, divided by its value at $t$, tends uniformly to one. Thus $y=2^{-x}$ passes the test.

Conversely take witnesses with errors tending to zero. Their ratios are bounded by $1+\epsilon$ since $R(0)=1$. For any fixed positive integer $n$, repeated use of the product estimate gives $R(1/n)^n\to1/2$, hence $R(k/n)\to2^{-k/n}$ for all fixed grid points in the interval. Approximate monotonicity and rational bounds on both sides of $x$ give $y=2^{-x}$ (at zero use $R(0)=1$). Extend this function $E$ by reciprocation to negative arguments. Its derivative $c=E'(0)$ is definable by a field limit and $\exp(x)=E(x/c)$. If $b$ is definable as stipulated, $D\exp(b)=P+o(1)$ recovers the period group by testing which translated differences tend to zero.
\end{proof}
For instance $b=\exp^{\circ k}$, $k\ge1$, qualifies: writing $b_j=\exp^{\circ j}$ gives $b_k'=\prod_{j=1}^k b_j$ and $b_k''/(b_k')^2=\sum_{j=1}^k b_{j-1}'/b_k'\to0$. The argument does not identify a general unknown $b$.

\subsection{Transfer to time one}
The natural amplitude is measured at the inverse time of the observed point. It need not be comparable to the original amplitude evaluated at that point.
\begin{prop}\label{transfer}
Suppose $F,G$ are trajectories with $F(t),G(t)=t+o(1)$, and $G$ is eventually differentiable with $G'(t)\to1$. Assume $D=F-G$ satisfies \eqref{amp} and
\[
 \frac{a(t+1)}{a(t)}\to q\in[0,\infty).
\]
Put $T=F^{-1}$ and $\widetilde a=a\circ T$. Then
\[
 f(x)-g(x)=\widetilde a(x)\big(qP(x+1)-P(x)+o(1)\big).
\]
The displayed profile is nonconstant except when $q=1$ and $1$ is a period of $P$. Outside this exception the hypotheses on $\widetilde a$ of either Proposition~\ref{ratio} or Theorem~\ref{window} suffice for $(\RF,f,g)$ to define $\Z$ without parameters.
\end{prop}
\begin{proof}
Write $x=F(t)=G(s)$. Then $s,t=x+o(1)$ and $G(s)-G(t)=D(t)$. By the mean value theorem at the two pairs of endpoints,
$G(s+1)-G(t+1)=(1+o(1))D(t)$, also valid when $s=t$. Subtract this from $D(t+1)$ to get $a(t)(qP(t+1)-P(t)+o(1))$. Use $a(t)=\widetilde a(x)$ and uniform continuity of $P$. If the profile is constant, equality of the ranges up to translation forces $q=1$ by comparing their lengths. Integration over a period then forces the constant to be zero.
\end{proof}

If $a(t)/a(F(t))\to L\in(0,\infty)$, we can replace $\widetilde a$ by $La$. For $F(t)=t+\kappa/t+o(t^{-1})$ with $\kappa\ne0$ and $a(t)=\exp(-t^\alpha)$, the log ratio is asymptotic to $\alpha\kappa t^{\alpha-2}$. Thus $L=\exp(2\kappa)$ for Gaussian decay, while above $\alpha=2$ the ratio tends to zero or infinity.

\subsection{Smooth pairs at every power in the exponent}
\begin{theorem}\label{allpowers}
For any $\alpha>0$ and any nonconstant smooth periodic function $P$, there exist individually o-minimal $C^\infty$ trajectories $F,G$ on a ray with
\[
 F(t)-G(t)=\exp(-t^\alpha)P(t)
\]
whose time-one maps $f,g$ each define real multiplication over addition and jointly define $\Z$ in $(\R;+,f,g)$, all without parameters. The pair therefore defines exactly the projective sets with parameters. Here $P$ may vanish on intervals and the integer formula may depend on the example.
\end{theorem}
\begin{proof}
\textit{Step 1. Construct the pair.}
For $y>0$ let $u(y)=\exp(-y^{-\alpha})P(1/y)$, and put $u(y)=0$ for $y\le0$. Every derivative on the right is bounded near zero by the exponential times a power of $1/y$, since the derivatives of $P$ are bounded. Thus $u$ is smooth and flat at zero. Apply \cite[Theorems 1 and 2(1)]{RSW} and use the formulas of Section~\ref{smooth} to get $F(t)=t+r(1/t)$ and $G(t)=t+s(1/t)$ with smooth $r,s$ vanishing at zero and the required difference. Both derivatives are $1+O(t^{-2})$, so the restrictions to sufficiently late rays are increasing and their time-one maps are individually o-minimal. Since $u$ is flat but nonzero on every neighborhood of zero, quasianalyticity as in Section~\ref{smooth} forces both $r$ and $s$ to have a nonzero Taylor coefficient. Thus both displacement corrections have nonzero power asymptotics, and each graph with addition defines order, $1$ and multiplication by Section~\ref{smooth}.

\textit{Step 2. Retain the first nonconstant profile.}
Set $a(t)=\exp(-t^\alpha)$ and $T=F^{-1}$. The unit ratio limit is $0$ for $\alpha>1$, $\e^{-1}$ for $\alpha=1$ and $1$ for $0<\alpha<1$. Except when $0<\alpha<1$ and $1\in\Per(P)$, Proposition~\ref{transfer} gives a nonconstant continuous periodic profile at amplitude $a(T(x))$.

In that exceptional case put $x=F(t)=G(v)$. As $v=t+o(1)$, the derivative bound on $G$ at both pairs of endpoints gives
\[
 G(v+1)-G(t+1)=(1+O(t^{-2}))D(t),
\]
also at zeros of $D$. By periodicity,
\begin{align*}
 f(x)-g(x)
 &= a(t)P(t)\left(\exp(-((t+1)^\alpha-t^\alpha))-1+O(t^{-2})\right)\\
 &=a(T(x))T(x)^{\alpha-1}\big(-\alpha P(x)+o(1)\big).
\end{align*}
Indeed $(t+1)^\alpha-t^\alpha\sim\alpha t^{\alpha-1}$, $t^{-2}=o(t^{\alpha-1})$ and $P(t)-P(x)\to0$. No division by the profile is needed.

\textit{Step 3. Verify the finite-difference hypothesis.}
Both amplitudes have the form $b_*(x)=\exp(-T(x)^\alpha)T(x)^\gamma$, with $\gamma=0$ or $\alpha-1$. Write $T(x)=x+k(1/x)$. To justify this representation, solve
\[
 k+r\left(\frac{y}{1+yk}\right)=0
\]
near $(y,k)=(0,0)$ by the implicit function theorem, since the partial derivative in $k$ there is one. Thus $k$ is smooth with $k(0)=0$. Now $T(x)^\alpha=x^\alpha(1+x^{-1}k(1/x))^\alpha$ and $\log T(x)-\log x$ is smooth in $1/x$ at zero. By the product and chain rules, for any integer $m>\alpha$,
\[
 (\log b_*)^{(m)}(x)=O(x^{\alpha-m})+O(x^{-m})=o(1).
\]
Integrating this derivative over the $m$ successive steps of length $h$ gives $\Del_h^m\log b_*(x)\to0$ for each fixed $h>0$. Using the recovered field operations, apply Theorem~\ref{window} to $f-g$. Neither $T$ nor $\alpha$ is named. The projective-set assertion follows as in Theorem~\ref{main}.
\end{proof}

\subsection{Comparison with a small-shift assumption}
In Proposition~\ref{transfer}, suppose that $a(t+u(t))/a(t)\to1$ for every $u(t)\to0$ and $q>0$. Then $\widetilde a(x)\sim a(x)$, by taking $u(t)=F(t)-t$. Under the amplitude hypothesis of Theorem~\ref{window}, Proposition~\ref{ratio} already applies. To see this, put $\psi=\log a$. For $h=1/n$, $n\ge1$, write $s_j(t)=\Del_h\psi(t+jh)$ for $j\in\Z$. For every $\epsilon>0$ there are $\delta,T>0$ such that $|\Del_u\psi(t)|<\epsilon$ for $|u|<\delta$ and $t>T$, since otherwise a sequence of violations defines a vanishing shift. Subdivision therefore bounds each $s_j$ on a tail. From any sequence $t\to\infty$ extract a diagonal subsequence along which all $s_j$ converge. The limiting sequence has zero $m$th difference since $\Del_h^{m+1}\psi\to0$. It is also $n$-periodic since
\[
 s_{j+n}(t)-s_j(t)=\Del_1\psi(t+(j+1)h)-\Del_1\psi(t+jh)\to0.
\]
A periodic polynomial sequence is constant, and summing the first $n$ terms gives $\log q$. Thus $\Del_h\psi\to(\log q)/n$. Telescoping handles all rational shifts, and a finite rational mesh with the small-shift estimate gives local uniform convergence to $s\log q$ for real shifts $s$.
\paragraph{Questions.}
For $p\ne q$, does the transition define a dense set with an ordering as in Proposition~\ref{equiv}(3)? Can it define multiplication on $\mathbb N$ even if (3) fails? Is there one parameter-free formula for real multiplication that works for all transitions in Theorem~\ref{main}?

Can one obtain disjoint examples among time-one maps specified by a classical functional equation independently of their interpolations? For equal parameters in Corollary~\ref{abelpair}, distinct Abel coordinates give identical time-one maps, whereas Theorem~\ref{main} separates the maps themselves.

In Proposition~\ref{transfer}, which higher-order hypotheses recover an oscillation after cancellation beyond the power scales of Theorem~\ref{allpowers}? Without the near-identity assumptions there is even an exact ambiguity: if $G=F\circ h$ and $h(t+1)=h(t)+1$, then $f=g$.

For real analytic $P$, when can both trajectories of Theorem~\ref{allpowers} be chosen real analytic? Finally, can the finite normalization in Theorem~\ref{window} be made uniform without a prescribed bound on the length of gaps in the support?

\paragraph{AI assistance and verification.}
OpenAI ChatGPT (GPT-6.3 Astra) developed most of the proofs, including the halving-time and coding arguments, assisted with literature searches, and drafted and revised the manuscript. Python with \texttt{mpmath} was used to check the halving-time asymptotics numerically.

Reports from Anthropic Claude Opus 5.6 and Google Gemini 3.1 Pro informed the revisions. Claude suggested the smooth reduction, the small-shift comparison, the type C question and its power-decay formulation, inverse-time amplitudes, smooth examples with exponential powers, and the equal-parameter Abel corollary.

Claude also suggested matching increments to recover real multiplication, comparing the argument with~\cite{Kato}, and clarifying the smoothness assumption. It proposed studying compact sets for the transition, local o-minimality for equal Abel parameters, and divergent increments. It also suggested stating Lemma~\ref{coding} separately and formulating the equivalence in Proposition~\ref{equiv}. No proof assistant was used.

\end{document}